\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Two-generator examples and quartic filling for OpenAI's counterexample to the Eilenberg-Ganea conjecture},
 pdfauthor={Mack Grenfell},
 pdfsubject={Groups of cohomological dimension two and geometric dimension three},
 pdfkeywords={Eilenberg-Ganea conjecture, cohomological dimension, small cancellation, Bestvina-Brady group, Dehn function},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\gd}{\operatorname{gd}}
\newcommand{\defi}{\operatorname{def}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\normal}[1]{\langle\!\langle #1\rangle\!\rangle}
\usepackage{tikz}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.8ex plus -.3ex minus -.2ex}{.7ex plus .1ex}{\normalfont\normalsize\bfseries\color{charcoal}}}
\makeatother
\newtheorem{remark}[theorem]{Remark}
\newtheorem{letterthm}{Theorem}

\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{20}{25}\selectfont\bfseries Two-generator examples and quartic filling\\ for OpenAI's counterexample\\ to the Eilenberg--Ganea conjecture\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
In September 2026 OpenAI gave a finitely generated group $G$ of integral cohomological dimension two and geometric dimension three, the kernel of the height map on a right-angled Artin group. We take this example and its dimension gap as input. First, we embed $G$ in groups $H$ with two generators and the same two dimensions. They are perfect and embed in $\GL_d(\Z)$ for some $d$, and for any given $M$ we can choose $H$ without nontrivial finite quotients of order at most $M$. Second, we show that $G$ and $H$ have quartic homological Dehn function, and that every finitely presented group of integral cohomological dimension two containing $G$ has Dehn function at least quartic. The lower bound counts distinct cells and holds for fillings over every field. Third, we restrict the ways to build such overgroups with stable letters: in a group of cohomological dimension $n$, a subgroup of type $\FP_n$ has only boundedly many distinct cosets whose stabilizers intersect in a group of dimension $n$. Finally, we combine the recent theorem of Bartholdi, Ionin, Kuzminskiy and Mikhailov on Whitehead's asphericity question with a criterion of Hillman: a finitely presented group of cohomological dimension two has geometric dimension three exactly if its deficiency is less than $b_1-b_2$. We do not find a finitely presented group with these dimensions. Whether one exists stays open.
\par\endgroup

\section{Results}

For a group $\Gamma$ let $\cd\Gamma$ be its cohomological dimension over $\Z$ and $\gd\Gamma$ the least dimension of a CW complex $K(\Gamma,1)$, with any number of cells. Eilenberg and Ganea \cite{eg} proved $\gd\Gamma\le\max(3,\cd\Gamma)$, and by Stallings \cite{stallings} and Swan \cite{swan} groups with $\cd\Gamma\le1$ are free. The question that remained was whether $\cd\Gamma=2$ implies $\gd\Gamma=2$. Bestvina and Brady \cite{bb} found candidates for a negative answer, and in September 2026 a preprint of OpenAI \cite{openai} settled one of them.

\begin{theorem}[OpenAI {\cite[Theorem~1.1]{openai}}]\label{t:openai}
There is a finite acyclic flag complex $L$ of dimension two, a triangulation of the presentation complex of $\langle x,y\mid x^2=y^5,\ x^2=(xy^{-1})^3\rangle$, such that the kernel $G$ of the map $A_L\to\Z$ sending each standard generator of the right-angled Artin group $A_L$ to $1$ is finitely generated and residually finite, with $\cd G=2$ and $\gd G=3$.
\end{theorem}

This group is of type $\FP_2$, but it is not finitely presented, because $L$ is not simply connected \cite{bb}. We write $G$ and $L$ for this group and this complex throughout. The exact triangulation is recalled in Section~\ref{s:square}. The present paper adds some examples and some obstructions around $G$. The statements that use Theorem~\ref{t:openai}, or other recent preprints, say so. We have not checked those preprints independently.

\begin{letterthm}\label{t:two}
Assume Theorem~\ref{t:openai}. For every $M\ge1$ there is a group $H$ that contains $G$ and has the following properties.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item $H$ is generated by two elements and is perfect.
\item $\cd H=2$ and $\gd H=3$.
\item $H$ embeds in $\GL_d(\Z)$ for some $d$. In particular $H$ is residually finite.
\item Every nontrivial finite quotient of $H$ has order greater than $M$.
\item $H$ has a free resolution of $\Z$ of length two by finitely generated free modules, but is not finitely presented.
\end{enumerate}
These groups fall into infinitely many isomorphism classes.
\end{letterthm}

Two generators are the least possible, since an infinite cyclic group has geometric dimension one and a nontrivial finite one has infinite cohomological dimension. The proof (Section~\ref{s:two}) is a corollary of Theorem~\ref{t:openai} and known results: classical small cancellation over free products, and, for part~(3), a theorem of Oreg\'on-Reyes \cite{or} that rests on work of Martin and Steenbock \cite{ms}. A consequence concerns linear representations.

\begin{corollary}\label{c:rep}
Assume Theorem~\ref{t:openai}. For every $r\ge1$ there is a group as in Theorem~\ref{t:two} for which every homomorphism to $\GL_s(\Z)$ with $s\le r$ is trivial.
\end{corollary}

For the second result, recall that a group $\Gamma$ of type $\FP_2$ has a finite \emph{homological presentation}: a finite generating set and finitely many trivial words such that the complex $W$ obtained from the Cayley graph by attaching a disc along each translate of each word has $H_1(W;\Z)=0$. The \emph{homological Dehn function} $\mathrm{FA}_\Gamma(n)$ is the maximum over integral $1$-cycles $z$ of $W$ with $\|z\|_1\le n$ of the least $\ell^1$-norm of an integral $2$-chain with boundary $z$. As usual $f\preceq g$ means $f(n)\le Ag(Bn+C)+Dn+E$ for some constants, and $f\simeq g$ means $f\preceq g\preceq f$. Up to $\simeq$ the function $\mathrm{FA}_\Gamma$ depends only on $\Gamma$ \cite[Proposition~2.24]{bks}. If $\Gamma$ is finitely presented, then each disc filling of a loop gives a $2$-chain whose norm is at most the area of the disc.

\begin{letterthm}\label{t:quartic}
Let $\Gamma$ be a group of type $\FP_2$ with $\cd\Gamma=2$ that contains $G$. There are a homological presentation complex $W$ of $\Gamma$, edge loops $z_n$ of length $4n$ in $W$ and a constant $\epsilon>0$ such that for all $n\ge1$ and all fields $k$, every $2$-chain over $k$ in $W$ with boundary $z_n$ has at least $\epsilon n^4$ distinct $2$-cells in its support. In particular $n^4\preceq\mathrm{FA}_\Gamma$, and if $\Gamma$ is finitely presented its ordinary Dehn function is $\succeq n^4$. If $H$ is a group constructed in Theorem~\ref{t:two}, then
\[
 \mathrm{FA}_G\simeq\mathrm{FA}_H\simeq n^4 .
\]
\end{letterthm}

This theorem uses the triangulation $L$ from \cite{openai} and the acyclicity of the level set, which goes back to \cite{bb}. It does not use $\gd G=3$. The case that motivates it is a finitely presented $\Gamma$. By monotonicity such a $\Gamma$ has $\gd\Gamma\ge3$ if Theorem~\ref{t:openai} holds, so it would be a finitely presented counterexample. \emph{We do not know whether any such $\Gamma$ exists.} The theorem says that it cannot be hyperbolic, act properly and cocompactly on a CAT(0) space, or have any other reason for a Dehn function below $n^4$. The hypothesis on the dimension is needed: $G$ lies in $A_L$, which has a quadratic Dehn function and $\cd A_L=3$. The upper bound for $G$ is essentially known \cite{dison,bks}. The lower bound depends on the triangulation, see Remark~\ref{r:bary}.

\begin{letterthm}\label{t:cosets}
Let $\Gamma$ be a group with $\cd\Gamma=n$, $1\le n<\infty$, and let $A_1,\dots,A_s$ be subgroups of type $\FP_n$. There are finite sets $F_1,\dots,F_s\subset\Gamma$ such that for every finite nonempty list of cosets $g_jA_{i_j}$
\[
 \cd\Bigl(\,\bigcap_jg_jA_{i_j}g_j^{-1}\Bigr)=n
 \quad\Longrightarrow\quad\bigcap_jg_jA_{i_j}F_{i_j}\ne\varnothing .
\]
In particular, a list for which this dimension is $n$ contains at most $\sum_i|F_i|$ distinct pairs $(i_j,g_jA_{i_j})$.
\end{letterthm}

Theorem~\ref{t:cosets} needs no preprint and no finiteness condition on $\Gamma$. For $n=2$ it limits attempts to put $G$ into a finitely presented group of dimension two by adding letters that move a fixed infinite set of relations around (Corollary~\ref{c:shift}). The last result is a translation of the finitely presented case. For a finitely presented group $\Gamma$ let $\defi\Gamma$ be the maximum of the number of generators minus the number of relators over all finite presentations, and let $b_i$ be the rational Betti numbers.

\begin{proposition}\label{p:def}
Let $\Gamma$ be a finitely presented group with $\cd\Gamma=2$. Assume the theorem of Bartholdi, Ionin, Kuzminskiy and Mikhailov that connected subcomplexes of aspherical $2$-complexes are aspherical \textup{\cite[Corollary~C]{bikm}}. Then the following are equivalent.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item $\gd\Gamma=2$.
\item $\Gamma$ has a finite $K(\Gamma,1)$ of dimension two.
\item $\defi\Gamma=b_1(\Gamma)-b_2(\Gamma)$.
\end{enumerate}
Since $\defi\Gamma\le b_1(\Gamma)-b_2(\Gamma)$ always, $\gd\Gamma=3$ if and only if $\defi\Gamma<b_1(\Gamma)-b_2(\Gamma)$.
\end{proposition}

The equivalence of (2) and (3) is Hillman's \cite[Theorem~2.8]{hillman} and does not need \cite{bikm}. Jin, Su and Yu \cite[Section~4]{jsy} already stated in 2013 that for finitely presented groups the Eilenberg--Ganea conjecture amounts to $\defi\Gamma=b_1-b_2$. Their argument compares finite complexes, and we did not find there a treatment of groups whose two-dimensional models might all be infinite. The step from (1) to (2) supplies this. The proposition is a reformulation. It does not bring us closer to an example, because one presentation that misses the bound proves nothing about the maximum over all presentations.

\subsection*{Earlier work}
The paper \cite{bikm} gives a second proof that some groups with $\cd=2$ have $\gd=3$, through \cite[Theorem~8.7]{bb}. It relies on another recent preprint, on equations over groups. Small cancellation quotients of free products are a standard way to embed groups in two-generator groups \cite[Chapter~V]{ls}, and their dimensions were studied in \cite{mps}. Homological Dehn functions of groups of type $\FP_2$, including quartic examples, are treated in \cite{bks}. The Dehn functions of finitely presented Bestvina--Brady groups are classified in \cite{cgm}, and $G$ is not of this kind. Our loops are adapted from the orthoplex groups of \cite{abddy}. That filling functions pass to subgroups in the top dimension goes back to Gersten and was proved in general by Hanlon and Mart\'inez-Pedroza \cite{hmp}, see also \cite{amp,kp}. Lemma~\ref{l:compare} is a version for type $\FP_2$ that also controls supports. Hillman \cite[Theorem~5]{hillmanhnn} proved that an $\FP_2$ subgroup of a $\mathrm{PD}_3$-group is not conjugate to a proper subgroup of itself, compare Corollary~\ref{c:shift}(1). We found no earlier proof of Theorems~\ref{t:two}, \ref{t:quartic} and \ref{t:cosets}.

\section{Two generators}\label{s:two}

\subsection*{The construction}
Let $g_1,\dots,g_m$ generate $G$ and put $g_{m+1}=g_{m+2}=1$. Fix $M\ge1$ and let $q=M!$. For $1\le i\le m+2$ let $\kappa=16i$ and
\[
 E_i(t)=q\,(\kappa,\,-\kappa-1,\,-\kappa-2,\,\kappa+3,\,\kappa+4,\,-\kappa-5,\,-\kappa-6,\,\kappa+7)+(0,0,0,0,0,0,0,t).
\]
The entries of $E_i(t)$ add up to $t$. Let $u_i=E_i(1)$ if $i=m+1$ and $u_i=E_i(0)$ otherwise, and let $v_i=E_i(1)$ if $i=m+2$ and $v_i=E_i(0)$ otherwise. Put
\[
 w_i=\prod_{j=1}^8a^{u_{ij}}b^{v_{ij}},\qquad r_i=g_i^{-1}w_i,\qquad
 H=\bigl(U*V\bigr)/\normal{r_1,\dots,r_{m+2}},
\]
where $U=G*\langle a\rangle$ and $V=\langle b\rangle$ with $a$, $b$ of infinite order.

The relators give $g_i=w_i$, so $a$ and $b$ generate $H$. In the abelianization of $H$ the relators read $g_i=0$ for $i\le m$, $a=0$ and $b=0$. So $H$ is perfect. Let $\varphi\colon H\to Q$ be a homomorphism onto a group of order at most $M$. All $q$-th powers in $Q$ are trivial, so $\varphi(w_{m+1})=\varphi(a)$ and $\varphi(w_{m+2})=\varphi(b)$. These words are trivial in $H$, hence $Q=1$. This proves (1) and (4).

\subsection*{Small cancellation}
In the free product $U*V$ the word $r_i$ has $16$ syllables, the first of which is $g_i^{-1}a^{u_{i1}}\in U$. The absolute values of the entries of $u_i$ lie in the interval $[16iq,(16i+7)q+1]$. They are distinct, and the intervals for different $i$ are disjoint. The same holds for the $v_i$. Send $U$ to $\langle a\rangle$ by killing $G$. We see that
\begin{equation}\label{e:syll}
\begin{minipage}{.8\textwidth}
all syllables of $r_1,\dots,r_{m+2}$ have infinite order, and if $s,s'$ are syllables at two different places in these words, then $s\ne s'$ and $s\ne s'^{-1}$.
\end{minipage}
\end{equation}

We use the small cancellation condition of \cite[Section~V.9]{ls} in the form of \cite[Section~2.1]{ms}. Let $\mathcal R$ consist of all conjugates of the $r_i^{\pm1}$ whose normal form $h_1\cdots h_l$ has $h_l\ne h_1^{-1}$. Such a conjugate is a cyclic permutation of $r_i^{\pm1}$, or it arises from one by splitting a syllable $s=s's''$ with $s',s''\ne1$ and reads $s''s_2\cdots s_{16}s'$. So its length is $16$ or $17$. A product $h_1\cdots h_l\cdot h_1'\cdots h_{l'}'$ of normal forms is weakly reduced if $h_lh_1'\ne1$. A \emph{piece} is an element $p$ for which there are $\rho\ne\rho'$ in $\mathcal R$ and weakly reduced products $\rho=pc$, $\rho'=pc'$. The condition $C'(1/6)$ requires that a piece $p$ of $\rho$ is shorter than $\frac16|\rho|$.

\begin{lemma}\label{l:sc}
Every piece has length at most two. So $\mathcal R$ satisfies $C'(1/6)$, and $U$ and $V$ embed in $H$.
\end{lemma}
\begin{proof}
In a weakly reduced product $pc$ only the last syllable of $p$ can merge with $c$. If $|p|\ge3$, then $\rho$ and $\rho'$ agree in the first two syllables. The second syllable of an element of $\mathcal R$ is a full syllable of some $r_i^{\pm1}$. By \eqref{e:syll} it determines $i$, the sign and the place. Hence $\rho=s''s_2\cdots s_{16}s'$ and $\rho'=t''s_2\cdots s_{16}t'$ with the same $s_2,\dots,s_{16}$ and $s's''=t't''$, where $s'$ or $t'$ may be trivial. The first syllables agree, so $s''=t''$, then $s'=t'$ and $\rho=\rho'$. Since $2<\frac{16}6$, the condition holds, and the factors embed by \cite[Corollary~V.9.4]{ls}.
\end{proof}

The lemma uses nothing about $G$. If $G$ is replaced by any group $G'$ with $m$ marked elements, the same words give a quotient $H'$ of $G'*\langle a\rangle*\langle b\rangle$ that contains $G'$.

\subsection*{A contractible complex}
Let $Y$ be the following $2$-complex. Its vertices are the cosets in $H/U\sqcup H/V$. For each $h\in H$ there is an edge $e_h$ from $hU$ to $hV$. For each $i$ and $h$, writing $r_i=s_1\cdots s_{16}$ in syllables, there is a $16$-gon attached along the edges
\[
 e_h,\ e_{hs_1},\ e_{hs_1s_2},\ \dots,\ e_{hs_1\cdots s_{15}} .
\]
Consecutive edges share the vertex whose type is that of the syllable between them. $H$ acts on $Y$ by left multiplication, freely on the edges and on the polygons.

\begin{lemma}\label{l:Y}
$Y$ is contractible, and the links of its vertices are graphs without loops and without multiple edges.
\end{lemma}
\begin{proof}
Let $T$ be the Bass--Serre tree of $U*V$ and $N$ the kernel of $U*V\to H$. By Lemma~\ref{l:sc} $N$ meets no conjugate of $U$ or $V$, so it acts freely on $T$. The graph $Y^{(1)}$ is $N\backslash T$, with fundamental group $N$. Lifted to $T$, the boundary of a polygon $(i,h)$ is a path from an edge $e_f$ to $e_{fr_i}$, where $f\in U*V$ lies over $h$. It represents $fr_if^{-1}$. All $f$ occur, and these elements generate $N$. So $Y$ is simply connected.

The edges at the vertex $hU$ are the $e_{hx}$ with $x\in U$. Each occurrence of a syllable $s\in U$ in some $r_i$ contributes to the link one edge from $x$ to $xs$ for each $x\in U$. There are no loops, since $s\ne1$. Two edges with the same endpoints would come from syllables $s,s'$ with $s'=s^{\pm1}$. By \eqref{e:syll} they come from the same place, and then $s^2=1$ unless the edges are equal, which is impossible. The same holds at $hV$.

Give each polygon the metric of a regular Euclidean $16$-gon with side $1$. A closed circuit in a link has at least three edges, each of length $\frac78\pi$, so its length exceeds $2\pi$. There is only one shape of cell. Hence the length metric on $Y$ is complete and locally CAT(0) \cite[Theorem~I.7.50 and Section~II.5]{bh}. Every loop in the metric topology is homotopic to an edge loop, so $Y$ is simply connected in this topology too, and it is CAT(0) by the theorem of Cartan and Hadamard. So $Y$ is contractible in the metric topology.

At vertices of infinite valence this is not the CW topology, so we argue once more. Let $c$ be a cellular $2$-cycle and $p$ an interior point of a polygon. Near $p$ both topologies are those of the plane. The image of $c$ in $H_2(Y,Y\setminus\{p\};\Z)=\Z$, computed in the metric topology, is the coefficient of $c$ at this polygon. It factors through $H_2(Y;\Z)=0$. So $c=0$. Therefore the CW complex $Y$ is simply connected with $H_2(Y;\Z)=0$, and it is contractible by the theorems of Hurewicz and Whitehead.
\end{proof}

\subsection*{Dimensions and finiteness}
The augmented cellular chain complex of $Y$ is an exact sequence
\begin{equation}\label{e:Y}
 0\to\Z H^{m+2}\to\Z H\to\Z[H/U]\oplus\Z[H/V]\to\Z\to0 .
\end{equation}
By \cite{openai} $G$ has a resolution of length two by finitely generated free modules, and hence so has $U=G*\langle a\rangle$. Induction from $U$ and $V$ gives such a resolution $R_2\to R_1\to R_0$ of the module $C_0(Y)$ in \eqref{e:Y}. Let $I$ be the kernel of $C_0(Y)\to\Z$. It has the resolution $\Z H^{m+2}\to\Z H$. The mapping cone of a chain map over the inclusion $I\to C_0(Y)$ is a resolution of $\Z$ by finitely generated free modules of ranks $\operatorname{rk}R_2+m+2$, $\operatorname{rk}R_1+1$ and $\operatorname{rk}R_0$ in degrees $2,1,0$. So $\cd H\le2$. As $G\le H$, we have $\cd H\ge\cd G=2$ and $\gd H\ge\gd G=3$, and $\gd H\le3$ by \cite{eg}. This proves~(2) and the first half of~(5).

$H$ is not finitely presented. To see this, write $G$ as the direct limit of finitely presented groups $G_1\to G_2\to\cdots$ on the generators $g_1,\dots,g_m$, where $G_k$ is defined by the first $k$ relators of an enumeration. Let $H_k$ be the group obtained from $G_k$ by the construction above. The marked groups $H_k$ are successive quotients with limit $H$. If $H$ were finitely presented, $H_k\to H$ would be an isomorphism for some $k$. By the remark after Lemma~\ref{l:sc} $G_k$ embeds in $H_k$, so the surjection $G_k\to G$ would be injective and $G$ finitely presented, which it is not.

\subsection*{Linearity}
Apply the construction to $A_L\supset G$ with the same elements $g_i$, and let
\[
 P=\bigl((A_L*\langle a\rangle)*\langle b\rangle\bigr)/\normal{r_1,\dots,r_{m+2}} .
\]
Lemma~\ref{l:sc} applies. The factors $A_L*\langle a\rangle$ and $\langle b\rangle$ are right-angled Artin groups on finite graphs, so they are fundamental groups of compact special cube complexes. By \cite[Proposition~1.5]{or} a quotient of a free product of finitely many virtually compact special groups by finitely many relators satisfying the classical $C'(1/6)$ condition is virtually compact special. So $P$ has a subgroup $P'$ of finite index that is the fundamental group of a compact special cube complex, and $P'$ embeds in a right-angled Artin group on a finite graph \cite{hw}. That group embeds in a right-angled Coxeter group of finite rank \cite{dj}, whose reflection representation is faithful and integral, because the bilinear form takes only the values $1,0,-1$ on the basis. So $P'$, and by induction from finite index also $P$, embeds in some $\GL_d(\Z)$.

Comparing presentations gives $P=A_L*_GH$, where $G$ embeds in $A_L$ and, by Lemma~\ref{l:sc}, in $H$. So $H$ embeds in $P$, and (3) follows. A nontrivial residually finite group has a nontrivial finite quotient. By (4) the least order of such a quotient of $H$ tends to infinity with $M$, so there are infinitely many isomorphism classes. This completes the proof of Theorem~\ref{t:two}.

\begin{proof}[Proof of Corollary~\ref{c:rep}]
Take $M=2^{r^2}$. Let $\varphi\colon H\to\GL_s(\Z)$ with $s\le r$. The image of its reduction modulo $2$ has order less than $2^{s^2}\le M$, so it is trivial by (4). The kernel of $\GL_s(\Z)\to\GL_s(\Z/2)$ is residually a finite $2$-group, because the kernels of $\GL_s(\Z/2^j)\to\GL_s(\Z/2)$ are $2$-groups. A perfect group has no nontrivial quotient that is a finite $2$-group. So $\varphi$ is trivial.
\end{proof}

\section{Loops that are expensive to fill}\label{s:square}

\subsection*{The level set}
Let $L$ be a finite flag complex of dimension two with $\tilde H_*(L;\Z)=0$, and write $a_p$ for the generator of $A_L$ belonging to the vertex $p$. Let $\lambda\colon A_L\to\Z$ be the height map with $\lambda(a_p)=1$ and $G_L$ its kernel. The universal cover $E$ of the Salvetti complex of $A_L$ is a cube complex with vertex set $A_L$, and $\lambda$ extends to $E$ linearly on cubes. Let $X=\lambda^{-1}(0)$. We use the following facts from \cite{bb}. Proofs are also in \cite[Lemma~4.4, Proposition~4.5]{openai}.

$X$ is a connected simplicial complex of dimension two with $\tilde H_*(X;\Z)=0$. Its vertices are the elements of $G_L$. Its edges join $ua_p$ and $ua_q$ for $\lambda(u)=-1$ and adjacent $p,q$. Its triangles have vertices $ua_p,ua_q,ua_r$ with $\lambda(u)=-1$, or $ua_pa_q,ua_qa_r,ua_ra_p$ with $\lambda(u)=-2$, where $pqr$ is a triangle of $L$. $G_L$ acts freely with finitely many orbits of cells. The triangle $pqr$ is called the \emph{type} of these triangles. It is determined by the triangle of $X$, as one sees in the abelianization of $A_L$. As $\dim X=2$ and $H_2(X;k)=0$ for every field $k$, a $1$-cycle bounds at most one $2$-chain over $k$, and it bounds one since $H_1(X;k)=0$.

Let $u\in A_L$ and $h=-\lambda(u)$. We define a chain map $T_u\colon C_*(L)\to C_*(X)$. It sends a vertex $p$ to $ua_p^h$. For a triangle $pqr$ the points
\[
 ua_p^ia_q^ja_r^l,\qquad i+j+l=h,
\]
with $i,j,l\ge0$ if $h\ge0$ and $i,j,l\le0$ if $h\le0$, are the lattice points of a triangle of side $|h|$ in a plane of $X$. It is divided into $h^2$ triangles of $X$ of type $pqr$, and $T_u$ sends $pqr$ to their sum with the induced orientation. An edge goes to the side of such a triangle. For $h=0$ all chains of positive dimension go to $0$. For an edge $[a,b]$ of $L$ we use the points $ua_a^{h-t}a_b^t$ on a line and write $[t,t']$ for the signed path from $t$ to $t'$, so $T_u[a,b]=[0,h]$. The following identity is used twice.

\begin{lemma}\label{l:cancel}
For adjacent $a,b$ and every $u\in A_L$
\[
 T_u[a,b]-T_{ua_a}[a,b]-T_{ua_b}[a,b]+T_{ua_aa_b}[a,b]=0 .
\]
If $\lambda(u)=-1$, then the first term is the edge from $ua_a$ to $ua_b$ and the second and third terms are zero.
\end{lemma}
\begin{proof}
All four paths lie on the line $ua_a^{h-t}a_b^t$, $t\in\Z$. They are $[0,h]$, $[0,h-1]$, $[1,h]$ and $[1,h-1]$. The second statement is clear.
\end{proof}

\subsection*{A square and a triangle}
\begin{proposition}\label{p:square}
Let $L$ be as above. Suppose that $L$ contains an induced square $Q$ with cyclically ordered vertices $c,r,v,s$, and that the unique integral $2$-chain $C$ with $\partial C=Q$ has a coefficient $\mu\ne0$ at a triangle $\tau$ that has no vertex in common with $Q$. Then for each $n\ge1$ there is an edge loop $z_n$ of length $4n$ in $X$ whose unique integral filling $D_n$ has coefficient $\pm\mu$ at
\begin{equation}\label{e:count}
 \sum_{|i|+|j|<n}(n-|i|-|j|)^2=\tfrac13(n^4+2n^2)
\end{equation}
triangles of type $\tau$.
\end{proposition}
\begin{proof}
Neither $c,v$ nor $r,s$ are adjacent, so the vertices of $Q$ generate a subgroup $F(a_c,a_v)\times F(a_r,a_s)$ of $A_L$, onto which $A_L$ retracts by killing the other generators. Let $b_0=1$, and for $i>0$ let $b_i$ be the prefix of length $i$ of $a_ca_va_ca_v\cdots$ and $b_{-i}$ the prefix of length $i$ of $a_va_ca_va_c\cdots$. Define $d_j$ in the same way with $r,s$ in place of $c,v$. The $b_i$ form a geodesic in the Cayley tree of $F(a_c,a_v)$ on which the labels $a_c$ and $a_v$ alternate, also at $b_0$. The same holds for the $d_j$. Put
\[
 u_{ij}=a_v^{-n}b_id_j,\qquad h_{ij}=-\lambda(u_{ij})=n-|i|-|j| .
\]

Consider $(i,j)$ with $|i|+|j|<n$. Let $e,w$ be the labels of the edges of the first geodesic from $b_i$ to $b_{i+1}$ and $b_{i-1}$, as vertices of $L$, and let $f,f'$ be the labels of the edges from $d_j$ to $d_{j+1}$ and $d_{j-1}$. Then $\{e,w\}=\{c,v\}$ and $\{f,f'\}=\{r,s\}$. So the loop $e,f,w,f'$ is $\epsilon_{ij}Q$ with $\epsilon_{ij}=\pm1$. Set
\[
 D_n=\sum_{|i|+|j|<n}\epsilon_{ij}T_{u_{ij}}C .
\]

\emph{The boundary.} We have $\partial D_n=\sum T_{u_{ij}}\bigl([e,f]+[f,w]+[w,f']+[f',e]\bigr)$. Each of the four edges belongs to a unit square of the lattice $\Z^2$ with corner $(i,j)$. Collect the terms by unit squares (Figure~\ref{f:diamond}). A unit square lies in one closed quadrant. Let $u$ belong to its corner nearest to the origin and let $a,b$ be the labels of its sides, so that the other corners belong to $ua_a$, $ua_b$ and $ua_aa_b$. Their heights are $-h$, $1-h$, $1-h$, $2-h$. Up to a common sign, the terms of this unit square are
\[
 T_u[a,b],\quad-T_{ua_a}[a,b],\quad-T_{ua_b}[a,b],\quad T_{ua_aa_b}[a,b],
\]
restricted to the corners with $|i|+|j|<n$, that is, with negative height. If $h\ge2$, at most the last corner is excluded, and then its term is zero anyway. So the sum vanishes by Lemma~\ref{l:cancel}. If $h=1$, only the first corner contributes, and it gives the edge between $ua_a$ and $ua_b$. If $h\le0$, there is no contribution.

There are $4n$ unit squares with $h=1$. The points $u_{ij}$ with $|i|+|j|=n$ are $4n$ distinct vertices of $X$, and the $4n$ edges join them cyclically. As the sum of these edges with their signs is a cycle, it is, up to orientation, a simple loop $z_n$ of length $4n$.

\emph{The interior.} The vertices of the triangles in $T_{u_{ij}}\tau$ have the form $u_{ij}x$ with $x$ in the subgroup generated by the vertices of $\tau$. The retraction onto $F(a_c,a_v)\times F(a_r,a_s)$ sends them to $u_{ij}$, and these elements are distinct. So the triangles of type $\tau$ in different summands are distinct, and no other type contributes to them. Each summand has $h_{ij}^2$ of them, with coefficient $\pm\mu$. There are $4l$ lattice points with $|i|+|j|=l\ge1$, so the number is
$n^2+4\sum_{l=1}^{n-1}l(n-l)^2=n^2+\frac13n^2(n^2-1)$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.82,>=stealth]
\fill[black!12] (1,0) rectangle (2,1);
\foreach \i in {-3,...,3}{\foreach \j in {-3,...,3}{
 \pgfmathtruncatemacro{\s}{3-abs(\i)-abs(\j)}
 \ifnum\s>0
  \draw[black!55] (\i,\j)--(\i+1,\j) (\i,\j)--(\i-1,\j) (\i,\j)--(\i,\j+1) (\i,\j)--(\i,\j-1);\fi}}
\draw[line width=1.1pt] (3,0)--(2,1)--(1,2)--(0,3)--(-1,2)--(-2,1)--(-3,0)--(-2,-1)--(-1,-2)--(0,-3)--(1,-2)--(2,-1)--cycle;
\foreach \i in {-3,...,3}{\foreach \j in {-3,...,3}{
 \pgfmathtruncatemacro{\s}{3-abs(\i)-abs(\j)}
 \ifnum\s>-1 \node[circle,fill=white,draw=black,inner sep=1.3pt,font=\scriptsize] at (\i,\j) {\s};\fi}}
\begin{scope}[xshift=7.1cm,yshift=-1.4cm,scale=2.6]
\fill[black!12] (0,0) rectangle (1,1);
\draw[black!55] (0,0) rectangle (1,1);
\node[below left] at (0,0) {$T_u[a,b]$};
\node[below right] at (1,0) {$-T_{ua_a}[a,b]$};
\node[above left] at (0,1) {$-T_{ua_b}[a,b]$};
\node[above right] at (1,1) {$T_{ua_aa_b}[a,b]$};
\node[below] at (.5,0) {$a$};\node[left] at (0,.5) {$b$};
\foreach \p in {(0,0),(1,0),(0,1),(1,1)} \fill \p circle (.022);
\end{scope}
\end{tikzpicture}
\caption{Left: the lattice points for $n=3$ with the numbers $h_{ij}$. At each point sits a copy of $C$, enlarged by the factor $h_{ij}$. The thick line is the loop $z_n$. Right: the four terms of the shaded unit square, which cancel.}\label{f:diamond}
\end{figure}

\subsection*{The triangulation of OpenAI}
We recall \cite[Lemma~4.1]{openai}. Let $K$ be the presentation complex of $\langle x,y\mid x^2y^{-5},\ x^2(xy^{-1})^{-3}\rangle$ with vertex $v$. Subdivide the circles $x$ and $y$ into at least three edges each. View the two $2$-cells as polygons $P_1,P_2$, and cone each from a new interior vertex $c_1$, $c_2$, with one radial edge for each corner of the polygon. Different corners give different radial edges, even if both lie at $v$. The result is a regular CW complex with triangular $2$-cells, called sectors, and $L$ is its order complex: the vertices of $L$ are the cells and the simplices are the chains of cells under inclusion. The boundary matrix of $K$ is $\left(\begin{smallmatrix}2&-5\\-1&3\end{smallmatrix}\right)$, of determinant one, so $L$ is acyclic.

\begin{lemma}\label{l:seed}
Let $r$ and $s$ be the radial edges of $P_1$ at the beginning and at the end of the first letter $x$ of $x^2y^{-5}$. Then $c=c_1,r,v,s$ is an induced square in $L$. Its integral filling $C$ has coefficient $\pm5$ at some triangle and coefficient $\pm3$ at another triangle, both without a vertex in $\{c,r,v,s\}$.
\end{lemma}
\begin{proof}
The $0$-cells $c$ and $v$ lie in both $1$-cells $r$ and $s$, and $r\ne s$. Cells of equal dimension are not comparable. So the square is induced. Regard $P_1$, $P_2$ as chains, the sums of their sectors. The word $x^2(xy^{-1})^{-3}$ equals $x^2(yx^{-1})^3$, so
\[
 \partial(3P_1+5P_2)=3(2x-5y)+5(-x+3y)=x .
\]
Let $F$ be the sum of the sectors of $P_1$ along the first letter $x$. Then $\partial F$ is $x$ plus the path from $v$ through $s$, $c$ and $r$ back to $v$, so $\partial(F-3P_1-5P_2)=\pm Q$ and $C=\pm(F-3P_1-5P_2)$. A triangle of $L$ formed by $c_2$, a radial edge of $P_2$ and a sector at it has coefficient $\pm5$. A triangle formed by a subdividing vertex of the circle $y$, an edge of this circle at it and a sector of $P_1$ over this edge has coefficient $\pm3$, since this sector is not in $F$. Neither triangle contains $c,r,v$ or $s$.
\end{proof}

So Proposition~\ref{p:square} applies to $G=G_L$ with $\mu=5$ and with $\mu=3$. For every field $k$, one of these two numbers is not zero in $k$. As $D_n$ is also the unique filling of $z_n$ over $k$, we obtain:

\begin{corollary}\label{c:X}
For $L$ as in Theorem~\ref{t:openai} and every field $k$, the unique $2$-chain over $k$ in $X$ with boundary $z_n$ has at least $\frac13(n^4+2n^2)$ triangles in its support. Its integral norm is at least $\frac53(n^4+2n^2)$.
\end{corollary}

\begin{remark}\label{r:bary}
The square exists because two radial edges have the same endpoints. If $L$ is replaced by the barycentric subdivision of a simplicial complex, the test fails. Then the vertices of $L$ are simplices, and in an induced square two of them, $\alpha$ and $\gamma$, are contained in the other two, $\beta$ and $\delta$. The simplex spanned by $\alpha\cup\gamma$ lies strictly between, so it is adjacent to all four, and $C$ consists of four triangles that meet $Q$. We make no claim about the filling functions for such triangulations.
\end{remark}

\section{Overgroups and the proof of Theorem~\ref{t:quartic}}

\begin{lemma}\label{l:compare}
Let $\Gamma$ be a group of type $\FP_2$ with $\cd\Gamma\le2$, and let $G_L\le\Gamma$ with $L$ as in Section~\ref{s:square}. There is a homological presentation complex $W$ of $\Gamma$ that contains $X$ as a $G_L$-invariant subcomplex. For each such $W$ there is a constant $\beta$ such that for every field $k$, every $1$-cycle $z$ of $X$ over $k$ with filling $D$ in $X$, and every $2$-chain $b$ in $W$ over $k$ with $\partial b=z$
\[
 \#\operatorname{supp}D\le\beta\,\#\operatorname{supp}b .
\]
For integral chains also $\|D\|_1\le\beta\|b\|_1$.
\end{lemma}
\begin{proof}
The $1$-skeleton of $X$ is the Cayley graph of $G_L$ for a finite list of generators, one for each edge of $L$, and the triangles of $X$ are the translates of finitely many triangles with trivial boundary words. Take a homological presentation of $\Gamma$ and add these generators, with words that define them, and these triangular words. The new complex $W$ is again a homological presentation complex, and it contains $X$.

\emph{Step 1: a bounded projection.} Let $Z_1=\ker(C_1(W)\to C_0(W))$, over $\Z$. The sequence $0\to Z_1\to C_1(W)\to C_0(W)\to\Z\to0$ is exact, so $Z_1$ is projective because $\cd\Gamma\le2$. As $H_1(W;\Z)=0$, the boundary $\partial\colon C_2(W)\to Z_1$ is onto and has a $\Z\Gamma$-linear section $\sigma$. Let $\pi=\sigma\partial\colon C_2(W)\to C_2(W)$. Then $\partial\pi=\partial$, and $\pi$ vanishes on $2$-cycles. Since $C_2(W)$ has a finite basis over $\Z\Gamma$, the support of $\pi(e)$ has bounded size for all $2$-cells $e$.

\emph{Step 2: a retraction.} Choose a $G_L$-equivariant map from the $1$-skeleton of $W$ to that of $X$ which is the identity on $X^{(1)}$. This is possible because $G_L$ acts freely on the vertices and edges and $X$ is connected. Let $\varphi$ be the induced chain map. For a $2$-cell $e$ of $W$ let $\varrho(e)$ be the unique integral $2$-chain in $X$ with boundary $\varphi(\partial e)$. By uniqueness $\varrho\colon C_2(W)\to C_2(X)$ is $\Z G_L$-linear, is the identity on $C_2(X)$ and satisfies $\partial\varrho=\varphi\partial$. In general it is not bounded, because $C_2(W)$ has infinitely many $G_L$-orbits of cells.

\emph{Step 3.} Tensor these maps with $k$. The module $C_1(W)/Z_1$ is a subgroup of the free abelian group $C_0(W)$, so $Z_1\otimes k\to C_1(W)\otimes k$ is injective and $\pi$ still vanishes on $2$-cycles over $k$. The chain $b-D$ is a $2$-cycle, so $\pi b=\pi D$. Since $\partial\varrho\pi D=\varphi\partial D=z$, uniqueness in $X$ gives
\[
 D=\varrho\pi D .
\]
Here $D$ lies in $X$, which has finitely many $G_L$-orbits of $2$-cells. Hence the cells occurring in $\pi(e)$ for $2$-cells $e$ of $X$ lie in finitely many $G_L$-orbits. Let $\varrho'$ agree with $\varrho$ on these orbits and be zero on all others. Then the supports of the chains $\varrho'(e)$ are bounded, and
\[
 D=\varrho'\pi D=\varrho'\pi b .
\]
The support of $\varrho'\pi(e)$ is bounded by a constant $\beta$ for all $2$-cells $e$ of $W$. This constant comes from the integral maps and does not depend on $k$. The same argument with norms gives the last statement.
\end{proof}

Corollary~\ref{c:X} and Lemma~\ref{l:compare} prove the first part of Theorem~\ref{t:quartic}, with $\epsilon=1/(3\beta)$. The statement on $\mathrm{FA}_\Gamma$ follows by its invariance. If $\Gamma$ is finitely presented, we can start with a finite presentation and obtain for $W$ the universal cover of a finite presentation complex. A disc diagram of area $N$ for $z_n$ gives a $2$-chain of norm at most $N$, so $N\ge\epsilon n^4$. The group $H$ is of type $\FP_2$ by Theorem~\ref{t:two}(5) with $\cd H=2$. This only uses the resolution of $G$ given by $X$. So $n^4\preceq\mathrm{FA}_G$ and $n^4\preceq\mathrm{FA}_H$. It remains to prove the upper bounds.

\subsection*{Upper bound for $G$}
This works for every $L$ as in Section~\ref{s:square}. Similar bounds are in \cite{dison} and \cite[Theorem~4.1]{bks}. Fix a vertex $o$ of $L$ and for each vertex $p$ an edge path $\ell_p$ from $o$ to $p$. Map the Cayley graph of $A_L$ to chains of $X$: a vertex $g$ goes to $ga_o^{-\lambda(g)}$ and the edge from $g$ to $ga_p$ goes to $T_g\ell_p-T_{ga_p}\ell_p$. Since $ga_p^{-\lambda(g)}=ga_p\cdot a_p^{-\lambda(ga_p)}$, this is a chain map $\Theta$. The boundary of the square with corners $g,ga_p,ga_pa_q,ga_q$ goes to
\[
 T_g\xi-T_{ga_p}\xi-T_{ga_q}\xi+T_{ga_pa_q}\xi,\qquad\xi=\ell_p-\ell_q .
\]
By Lemma~\ref{l:cancel} we may replace $\xi$ by the cycle $\xi+[p,q]$ without changing the sum. This cycle bounds a fixed chain in $L$, so the image of the boundary of the square bounds a chain of norm $O((1+|\lambda(g)|)^2)$.

Let $z$ be an edge loop of length $N$ in $X$, starting at $1$. Replace each edge, from $ga_p$ to $ga_q$ with $\lambda(g)=-1$, by the path through $ga_pa_q=ga_qa_p$. This gives a loop $z'$ of length $2N$ in the Cayley graph of $A_L$. Its word is trivial in $A_L$, so it can be reduced to the empty word by $O(N^2)$ exchanges of commuting neighbours and by free cancellations, without increasing the length. All heights that occur are at most $2N$ in absolute value. So $\Theta(z')$ bounds a chain of norm $O(N^2\cdot N^2)$. Finally, $\Theta(z')$ and $z$ differ, for each edge of $z$, by a cycle that bounds with bounded norm. Indeed, let $g'=ga_pa_q$ be the intermediate vertex, of height $1$. As $T_y$ is zero on edges for $\lambda(y)=0$, the edge of $z$ from $ga_p$ to $ga_q$ contributes $T_{g'}(\ell_p-\ell_q)$ to $\Theta(z')$, while the edge itself is $T_{g'}[q,p]$, and both have the same boundary. So $z$ bounds a chain of norm $O(N^4)$. An integral $1$-cycle is a sum of edge loops with the same total length, and we get $\mathrm{FA}_G\preceq n^4$.

\subsection*{Upper bound for $H$}
Let $W_H$ be the complex obtained from the Cayley graph of $H$ for the letters $a,b$ and the generators of $G$ that belong to the edges of $L$, by attaching discs along the translates of the triangular words of $X$ and of the relators $r_i$, spelled in these letters. We show that every edge loop $z$ of length $n$ bounds a chain of norm $O(n^4)$ in $W_H$. This proves $H_1(W_H;\Z)=0$ again, and the bound.

Subdivide the edges of the complex $Y$ from Lemma~\ref{l:Y} at their midpoints. Map $h\in H$ to the midpoint of $e_h$, and an edge from $h$ to $hx$ with a letter $x$ of $U$ or $V$ to the two half-edges from the midpoint of $e_h$ through $hU$ or $hV$ to the midpoint of $e_{hx}$. After removing backtracks, the image of $z$ is an edge loop $\bar z$ of length $l\le n$ in $Y$, or a point, and its chain has not changed.

\emph{$\bar z$ bounds a chain of at most $l/2$ polygons.} Let $l>0$ and take a disc diagram for $\bar z$ in $Y$ with the least number of faces. An interior vertex has valence at least three. Valence one is impossible since consecutive edges of a polygon are distinct. If the valence is two, the two corners give link edges with the same endpoints, hence the same link edge by Lemma~\ref{l:Y}. So the corners are the same corner of the same polygon of $Y$, they belong to two different faces of the diagram, and these form a cancelling pair, contrary to minimality. Let $V,E,F$ be the numbers of vertices, edges and faces. At most $l$ vertices lie on the boundary, so
\[
 16F=2E-l,\qquad 3(V-l)\le2E,\qquad V-E+F=1 .
\]
This gives $1\le\frac56l-\frac53F$ and $F<\frac l2$.

\emph{Splitting the rest.} The boundary of the polygon $(i,h)$ is the image of the translate by $h$ of the loop $r_i$ in $W_H$, because the half-edges inside one syllable cancel. Subtract the corresponding $F$ translates of relators from $z$. The remaining $1$-cycle $y$ has norm $O(n)$ and its image in the chains of the subdivided $Y$ is zero. Write $y$ as the sum of its parts in the cosets $hU$ and $hV$, where an edge belongs to the coset given by its letter. The coefficient of the image of $y$ at the half-edge from the midpoint of $e_h$ to $hU$ is, up to sign, the coefficient at $h$ of the boundary of the part in $hU$. So all parts are cycles. The parts in the cosets of $V$ are cycles in lines and vanish. In a coset of $U=G*\langle a\rangle$ we repeat the argument with the Bass--Serre tree of this free product in place of $Y$. A cycle in a tree is zero, so the part splits into cycles in cosets of $G$ and cycles in lines, which vanish. The cycles in the cosets of $G$ have total norm $O(n)$. By the bound for $G$ they bound chains of total norm $O(n^4)$, since $\sum n_i^4\le(\sum n_i)^4$. This completes the proof of Theorem~\ref{t:quartic}.\qed

\section{Intersections in the top dimension}

\begin{proof}[Proof of Theorem~\ref{t:cosets}]
Let $P$ be a projective resolution of $\Z$ over $\Z\Gamma$ of length $n$. Choose a split embedding $\iota\colon P_n\to\Z[\Gamma\times J]$ into a free module, where $J$ is a set, and a retraction $p$ with $p\iota=\id$. As $A_i$ is of type $\FP_n$ and $\cd A_i\le n$, there is a projective resolution $Q^i$ of $\Z$ over $\Z A_i$ of length $n$ with $Q^i_n$ finitely generated. Choose an augmentation-preserving $A_i$-chain map $\alpha^i\colon Q^i\to P$. Since $Q^i_n$ is finitely generated, the image of $\iota\alpha^i_n$ lies in $\Z[A_i\Delta_i]$ for a finite set $\Delta_i\subset\Gamma\times J$. Let $F_i$ be the projection of $\Delta_i$ to $\Gamma$.

Let $g_1A_{i_1},\dots,g_tA_{i_t}$ be a list of cosets with intersection $K=\bigcap_jg_jA_{i_j}g_j^{-1}$, and let $(C,\partial)$ be a projective resolution of $\Z$ over $\Z K$ of length $n$. For each $j$ compose a chain map $C\to Q^{i_j}$ over the injection $x\mapsto g_j^{-1}xg_j$ of $K$ into $A_{i_j}$ with $\alpha^{i_j}$ and with left multiplication by $g_j$ on $P$. The result is an augmentation-preserving $K$-chain map $f^j\colon C\to P$, and
\[
 \im(\iota f^j_n)\subset\Z[X_j],\qquad X_j=g_jA_{i_j}\Delta_{i_j} .
\]
The sets $X_j$ are $K$-invariant. Any two of the maps $f^j$ are $K$-homotopic. As $P_{n+1}=0$, we get $f^1_n-f^j_n=\eta_j\partial$ with $K$-maps $\eta_j\colon C_{n-1}\to P_n$.

Let $\mathbf X=\bigcap_jX_j$. The complement of $\mathbf X$ in $\Gamma\times J$ is the disjoint union of the $K$-invariant sets $B_j$ of those elements that lie in $X_1,\dots,X_{j-1}$ but not in $X_j$. Let $\pi_j$ be the projection to $\Z[B_j]$. Then $\pi_j\iota f^j_n=0$, so $\pi_j\iota f^1_n=\pi_j\iota\eta_j\partial$. Adding up, with $\theta=\sum_j\pi_j\iota\eta_j$ and the projection $\pi_{\mathbf X}$ to $\Z[\mathbf X]$,
\[
 \iota f^1_n=\pi_{\mathbf X}\iota f^1_n+\theta\partial .
\]
Let $f'\colon P\to C$ be an augmentation-preserving $K$-chain map. It exists because $P$ is also a projective resolution over $\Z K$. Since $f'f^1$ is homotopic to the identity and $C_{n+1}=0$, we have $f'_nf^1_n=\id+\eta'\partial$. Apply $f'_np$ to the last display:
\begin{equation}\label{e:split}
 \id_{C_n}=f'_np\,\pi_{\mathbf X}\,\iota f^1_n+(f'_np\,\theta-\eta')\partial .
\end{equation}
If $\mathbf X=\varnothing$, then $\partial\colon C_n\to C_{n-1}$ has a left inverse. So $C_{n-1}/\partial C_n$ is projective and $\cd K\le n-1$.

Hence $\cd K=n$ implies $\mathbf X\ne\varnothing$, and the projection of an element of $\mathbf X$ to $\Gamma$ lies in $\bigcap_jg_jA_{i_j}F_{i_j}$. If $\gamma$ is in this intersection, then $g_jA_{i_j}=\gamma f^{-1}A_{i_j}$ for some $f\in F_{i_j}$. So for each $i$ at most $|F_i|$ different cosets of $A_i$ occur.
\end{proof}

The hypothesis $\FP_n$ cannot be replaced by $\FP_{n-1}$. The kernel $A$ of the map $F_2\times F_2\to\Z$ that sends each of the four standard generators to $1$ is finitely generated and contains $\Z^2$, so $\cd A=2=\cd(F_2\times F_2)$. But $A$ is normal of infinite index, so all of its infinitely many cosets have the same stabilizer.

For $n=2$ the conclusion is that the intersection is free, by the theorem of Stallings and Swan.

\begin{corollary}\label{c:shift}
Let $\cd\Gamma=2$ and let $A\le\Gamma$ be of type $\FP_2$ and not free, for instance $A=G$. There is a number $N$ with the following properties.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item If $t\in\Gamma$ and $tAt^{-1}\le A$, then $tAt^{-1}=A$ and $t^m\in A$ for some $m$ with $1\le m\le N$.
\item If $t\in\Gamma$ has no positive power in $A$, then $\bigcap_{k=0}^Nt^kAt^{-k}$ is free.
\item If $\Gamma$ acts without inversions on a tree with finitely many orbits of edges, and all edge stabilizers are of type $\FP_2$, then there is a number $N'$ such that a subgroup of $\Gamma$ that is not free fixes at most $N'$ edges.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $N=|F_1|$ in Theorem~\ref{t:cosets} for the single subgroup $A$. If no $t^m$ with $1\le m\le N$ lies in $A$, then $A,tA,\dots,t^NA$ are $N+1$ distinct cosets, so $\bigcap_{k=0}^Nt^kAt^{-k}$ has cohomological dimension at most one and is free. This proves (2). In (1) this intersection is $t^NAt^{-N}\cong A$, which is not free. So $t^m\in A$ for some $1\le m\le N$, and $A=t^mAt^{-m}\le tAt^{-1}\le A$. For (3) let $A_1,\dots,A_s$ be stabilizers of representatives of the edge orbits. The edges correspond to the pairs $(i,gA_i)$ and have the stabilizers $gA_ig^{-1}$. If a subgroup fixes more than $\sum|F_i|$ edges, it lies in a free group.
\end{proof}

Here is what this means for $G$. A natural attempt to make $G$ finitely presented is to embed it in a larger group with a letter $t$ whose conjugations produce all relations of $G$ from finitely many, as in the usual embedding theorems. If $\cd\Gamma=2$ is to be kept, then no nonfree subgroup can lie in all the groups $t^kGt^{-k}$, $0\le k\le N$, unless a power of $t$ is in $G$. In particular, a properly ascending HNN extension of $G$ has dimension three. Other ways to embed $G$ are not excluded.

\section{The finitely presented case}

\begin{proof}[Proof of Proposition~\ref{p:def}]
(1)$\Rightarrow$(2). Let $Y$ be a two-dimensional $K(\Gamma,1)$. We may take $Y$ to be a simplicial complex \cite[Theorem~2C.5]{hatcher}. Let $D$ be a finite connected simplicial $2$-complex with $\pi_1(D)\cong\Gamma$ and $f\colon D\to Y$ a simplicial map that is an isomorphism on fundamental groups. We construct connected complexes $Y_0,Y_1,\dots$ and surjective simplicial maps $f_i\colon D\to Y_i$. Let $Y_0=f(D)$. If $f_i$ is not surjective on fundamental groups, let $\widehat Y_i\to Y_i$ be the connected covering that belongs to the image of $\pi_1(D)$, lift $f_i$ to $\widehat Y_i$ and let $Y_{i+1}$ be the image of the lift. The map $Y_{i+1}\to Y_i$ is surjective. If $Y_{i+1}$ had as many simplices as $Y_i$, this map would be an isomorphism, and its inverse would be a section of the covering $\widehat Y_i\to Y_i$. Then $\pi_1(\widehat Y_i)\to\pi_1(Y_i)$ would be surjective, but the covering is not trivial. So the number of simplices increases strictly. It is bounded by the number of simplices of $D$, and the construction stops at some $Y_m$ for which $\pi_1(D)\to\pi_1(Y_m)$ is surjective. The composition $\pi_1(D)\to\pi_1(Y_m)\to\pi_1(Y)$ is an isomorphism, so $\pi_1(Y_m)\cong\Gamma$.

Subcomplexes of aspherical $2$-complexes are aspherical by \cite[Corollary~C]{bikm}, and so are coverings of aspherical complexes. So $Y_0,\widehat Y_0,Y_1,\dots,Y_m$ are aspherical, and $Y_m$ is a finite $K(\Gamma,1)$ of dimension two.

(2)$\Rightarrow$(3). A presentation with $g$ generators and $\varrho$ relators has a presentation complex $K$ with $g-\varrho=b_1(\Gamma)-b_2(K)$, and $b_2(K)\ge b_2(\Gamma)$ by Hopf's theorem. So $\defi\Gamma\le b_1(\Gamma)-b_2(\Gamma)$. Collapsing a maximal tree in a finite two-dimensional $K(\Gamma,1)$ gives a presentation with equality.

(3)$\Rightarrow$(1). We repeat Hillman's proof \cite[Theorem~2.8]{hillman}. Let $K$ be the presentation complex of a presentation with $g-\varrho=b_1(\Gamma)-b_2(\Gamma)$. The cellular chains of its universal cover form an exact sequence $0\to\pi_2(K)\to\Z\Gamma^{\varrho}\to\Z\Gamma^g\to\Z\Gamma\to\Z\to0$. As $\cd\Gamma=2$, the image $B$ of $\Z\Gamma^\varrho$ in $\Z\Gamma^g$ is projective. So $\Z\Gamma^\varrho\cong\pi_2(K)\oplus B$ and $\pi_2(K)$ is finitely generated and projective. From the resolution $0\to B\to\Z\Gamma^g\to\Z\Gamma\to\Z\to0$ we get $\dim_\Q(\Q\otimes_{\Z\Gamma}B)=g-1+(1-b_1+b_2)=\varrho$, hence $\Q\otimes_{\Z\Gamma}\pi_2(K)=0$. The weak Bass conjecture holds for $\Gamma$ by Eckmann \cite{eckmann}, because $\cd\Gamma=2$. So the Kaplansky rank of $\pi_2(K)$ is zero, and $\pi_2(K)=0$ by Kaplansky's theorem. Thus $K$ is a $K(\Gamma,1)$.

The last sentence of the proposition follows since $2\le\gd\Gamma\le3$ by \cite{eg}.
\end{proof}

The finitely generated examples do not contradict the proposition. For $G$ and $H$ the deficiency is not defined, because they have no finite presentation. The question for finitely presented groups is not answered here:

\medskip\noindent\textbf{Open question.} \emph{Is there a finitely presented group $\Gamma$ with $\cd\Gamma=2$ and $\gd\Gamma=3$? In particular, is there a finitely presented group of cohomological dimension two that contains $G$?}
\medskip

By Theorem~\ref{t:openai} a positive answer to the second question gives one to the first. By Theorem~\ref{t:quartic} the Dehn function of such a $\Gamma\supset G$ would be at least quartic. If a finitely presented example $\Gamma$ of any kind exists, the construction of Section~\ref{s:two} applied to $\Gamma$ in place of $G$ gives a perfect one with two generators, still finitely presented. Linearity would not follow.

\section*{Checks by computer}
The proofs do not depend on computations. Two programs in the repository test Section~\ref{s:square} and the exponents of Section~\ref{s:two}. The second was written independently of the first. It rebuilds $L$ for circles of length $3,4,5$, confirms its dimension and its acyclicity modulo $2,3,5$ and $1000003$, and finds the boundary of $C$. For circles of length $3$, where $L$ has $103$ vertices and $270$ triangles, and for $n\le5$ it builds the whole chain $D_n$ in $A_L$ with a normal form and confirms that $\partial D_n$ is one simple loop of length $4n$ and that \eqref{e:count} holds. In the largest case, $n=48$, it represents the free groups by integer matrices. It confirms the loop of length $192$ and counts $1\,771\,008$ distinct triangles of one type.

\section*{Contributions and use of AI}
AI systems run by Mack Grenfell found and wrote the mathematics. GPT-6.3 Astra in Codex found the statements and wrote the first drafts and the first program. Claude Opus 5.6 selected the results for this paper, derived the proofs again, rewrote them, added references and wrote the second program. The underlying example and its dimension gap are due to OpenAI \cite{openai}. No person has checked the proofs. The paper has not been peer reviewed, and there is no formal verification of its statements. The preprints \cite{openai} and \cite{bikm} are recent and are used as stated there. Programs and source are at \url{https://github.com/macklpgr/eilenberg-ganea-two-generators}.

\end{document}